\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\jumpProof}[1]{\hyperref[#1]{\textup{Proof}}}
\allowdisplaybreaks[1]
\title[Seventh powers at reciprocal arguments]{Normalized dilations of seventh powers of central binomial coefficients at reciprocal arguments}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 27, 2026}
\hypersetup{pdftitle={Normalized dilations of seventh powers of central binomial coefficients at reciprocal arguments},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newcommand{\R}{\mathcal R}
\newcommand{\B}{\mathcal B}
\newcommand{\J}{\mathcal J}
\newcommand{\T}{\mathcal T}

\newcommand{\D}{\mathcal D}
\newcommand{\ph}{\varphi}
\newcommand{\F}{\mathbb F}
\newcommand{\QQ}{\mathbb Q_p}
\newcommand{\ep}{e_p}
\newcommand{\cp}{d_p}
\newcommand{\pt}{\phantomsection}

\begin{document}
\begin{abstract}
We study the two weighted seventh powers in Sun's Conjecture 32. An exact difference identity gives positive finite sums and the two integer divisibilities. For every odd prime the two dilation errors, after normalization, are values of one restricted power series. We determine its first digit at all arguments. The common digit is a Bernoulli multiple for primes at least seven, and one power of the prime is lost at five. The proof divides an odd difference in a parameter of a Wilf--Zeilberger pair. Commutation with the index difference restricts the remainder to a scalar multiple of the original pair. A coefficient at the origin eliminates this scalar. The central value is an explicit limit of inverse fourth powers. A second digit formula gives exact valuation laws in terms of a unique zero at the primes thirty-one and thirty-seven. We also give a seven-dimensional criterion for general weights.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Z.-W. Sun's Conjecture~32 \cite[pp.~27--28]{sun} pairs a full sum with a half sum. Their geometric arguments become reciprocal after extracting the powers of four from the central binomial coefficients. The analytic identity for the convergent series and its inverse-binomial companion are treated together by Au \cite[Example XI]{au}. The free parameter introduced in the form of the Gourevitch series given by Guillera \cite[\S4.5]{guillera} suggests a second direction for finite differences. We use this parameter after a change of indices, and verify the resulting finite identities directly. Theorem~A and Section~3 of the earlier fifth-power study \cite{comp} motivate the use of restricted series. We give all finite identities, analytic bounds and division arguments needed for seventh powers here.

For nonnegative integral $j$ and an indeterminate $x$ define
\begin{align*}
 B_j&=\binom{2j}j,\qquad h_j=B_j/4^j,\qquad q=64,\\
 u_j&=q^j h_j^7=B_j^7/256^j,\qquad
 v_j=q^{-j}h_j^7=B_j^7/2^{20j},\\
 P(x)&=21x^3+22x^2+8x+1=(3x+1)(7x^2+5x+1),\\
 L(x)&=168x^3+76x^2+14x+1=-8P(-x-1/2).
\end{align*}
For integers $m\ge0$ put $S_m=\sum_{0\le j<m}u_j P(j)$ and $V_m=\sum_{0\le j<m}v_j L(j)$. Throughout the paper $p$ is an odd prime, $h=(p-1)/2$, $\chi=(-1)^h$, and $v_p$ denotes the valuation on the $p$-adic field $\QQ$ normalized by $v_p(p)=1$, $v_p(0)=+\infty$. Its valuation ring is $\Zp$. For integers $m,a\ge0$ write
\[
 D(m)=S_{pm}-p^3 S_m,\qquad
 E(2a+1)=V_{pa+h+1}-\chi p^3 V_{a+1}.
\]
The Bernoulli numbers $\B_i$ are given by $\sum_i\B_i t^i/i!=t/(e^t-1)$. Define
\[
 \ep=8-\boldsymbol 1_{p=5},\qquad
 \cp=\begin{cases}
 1 & p=3,\\
 4 & p=5,\\
 93\B_{p-5}/10 & p\ge7 .
 \end{cases}
\]
Let $\R=\Zp\langle x\rangle$ consist of power series with integral coefficients tending to zero. Congruences between series are coefficientwise. Similarly $\Zp\langle x,k\rangle$ uses total degree and the coefficient valuations tend to infinity with this degree. For $s\ge0$ and $r\ge1$ integral put $H_s^{(r)}=\sum_{i=1}^s i^{-r}$ and $H_s=H_s^{(1)}$.

For comparison, in the notation just defined, the first bound of \cite[Theorem A]{comp} at base $-256$ is $5+5v_p(n B_n)$ for $p>3$. The prime-length term there has correction $-7p^5\B_{p-3}/6$ modulo $p^6$. Here the index factor and the binomial factor require different exponents.

\subsection*{Main results}
\begin{thm}[Normalized dilations]\label{main}
For every odd prime $p$ there is a series $Z_p\in\R$ with
\[
 Z_p(x)\equiv\cp\pmod p
\]
such that for all $m\ge1$ and all $a\ge0$ one has
\begin{align*}
 D(m)&=p^{\ep}m^8 u_m\,Z_p(m),\\
 E(2a+1)&=\frac{\chi p^{\ep}}{32}(2a+1)^8 v_a\, Z_p(-a-1/2).
\end{align*}
\hfill\jumpProof{pmain}
\end{thm}
Here is the translation into \cite[Conjecture~32(i)]{sun}. For the half sum take $n=2a+1$. Its upper indices are $(pn-1)/2=pa+h$ and $(n-1)/2=a$, and $\binom{n-1}{(n-1)/2}=B_a$. Inserting $u_m,v_a$ and dividing the equalities in $\QQ$ therefore gives
\begin{align*}
 \frac{D(m)}{(pm)^8B_m^7}
 &=p^{\ep-8}\,256^{-m} Z_p(m),\\
 \frac{E(n)}{(pn)^8\binom{n-1}{(n-1)/2}^{7}}
 &=p^{\ep-8}\,\chi\,2^{-20a-5} Z_p(-n/2).
\end{align*}
Both geometric factors are units. Thus the quotients are integral whenever $p\ne5$, even if a binomial coefficient or the multiplier is divisible by a high power of $p$. At five the two values of $Z_5$ are congruent to $4$ modulo five, so both quotients have valuation exactly $-1$.

\begin{thm}[Integer divisibility]\label{divis}
For every integer $m>1$,
\[
 \frac{256^{m-1}S_m}{2m^3 B_m^3}\in\mathbb Z_{>0},\qquad
 \frac{2^{20(m-1)}V_m}{2m^3 B_m^3}\in\mathbb Z_{>0}.
\]
\hfill\jumpProof{pdivis}
\end{thm}
This gives \cite[Conjecture~32(ii)]{sun} by a finite argument independent of Theorem~\ref{main}.

The criterion that led to the analytic problem also works for more general weights. For this statement replace $P$ by any $P_0\in\Zp[x]$ of degree at most six and $L$ by $L_0(x)=-8P_0(-x-1/2)$. Subscripts $0$ on the sums and errors denote this change. Let
\[
 \J f=q(x+1/2)^7 f(x+1)-x^7 f(x),\qquad
 A_0(k)=\frac{D_0(k+1)-D_0(k)}{u_k}\quad(k\ge0).
\]
The values $A_0(k)$ have a unique extension to $\R$ by Lemma~\ref{transfer}.
\begin{thm}[A criterion for reflected weights]\label{eq}
For every prime $p\ge11$ and the weights $P_0,L_0$ above, the following assertions are equivalent.
\begin{align}
 &\frac{D_0(m)}{(pm)^8 B_m^7}\in\Zp\qquad(m\ge1),\label{full}\\
 &\frac{E_0(2a+1)}{p^8(2a+1)^8 B_a^7}\in\Zp\qquad(a\ge0),\label{half}\\
 &A_0=\J Q_0\quad\text{for some }Q_0\in\R\text{ with }Q_0(0)=0.\label{exact}
\end{align}
The last assertion amounts to the vanishing of seven remainder coefficients and one evaluation under a unique division. When it holds, $Q_0\in p^8 x\R$.
\hfill\jumpProof{peq}
\end{thm}

\begin{cor}[Local integer divisibility]\label{integ}
Let $p\ge11$, $W(m)=v_p(m B_m)$ and $1\le r\le7$ be integral. For this equivalence allow any $P_0\in\R$, with $L_0$ defined by the same reflection. Then
\[
 \left(\forall m\ge1,\ v_p(S_{0,m})\ge rW(m)\right)
 \quad\Longleftrightarrow\quad
 \left(\forall m\ge1,\ v_p(V_{0,m})\ge rW(m)\right).
\]
For the polynomial weights of Theorem~\ref{eq}, either of \eqref{full} and \eqref{half} implies both bounds with $r=3$.
\hfill\jumpProof{pinteg}
\end{cor}

The following results concern the two-variable interpolation behind Theorem~\ref{main}.
Write $c(j)=(1/2)_j$ for $j\ge0$, where $(a)_j=a(a+1)\cdots(a+j-1)$, and put $c(-j)=(-1)^j/c(j)$ for $j>0$. The recurrence $c(j+1)=(j+1/2)c(j)$ then holds on all of $\mathbb Z$. For factorial denominators use $1/j!=0$ when $j<0$. Define, for integers $x,k\ge0$,
\begin{align*}
 T(x,k)&=q^x h_x^3
 \left(\frac{c(x+k)c(x-k)}{(x+2k)!(x-2k)!}\right)^2,\\
 P(x,k)&=(3x+1)(7x^2+5x+1-4k^2).
\end{align*}
For integers $n,k\ge0$ set
\[
 \mathcal L_n(k)=\sum_{j=0}^{n-1}T(j,k)P(j,k),\qquad
 \D_n(k)=\mathcal L_{pn}(pk)-p^3\mathcal L_n(k).
\]
We denote by $\mathcal Z_p$ the extension to $\Zp\langle x,k\rangle$ of the values
\[
 \mathcal Z_p(n,k)=
 \frac{\D_n(k)}{p^{\ep}n^4(n^2-4k^2)^2T(n,k)}\qquad(n>2k).
\]
The denominator is nonzero on this range. The extension is unique since, for fixed $k$, the admissible $n$ are dense in $\Zp$, and nonnegative $k$ are dense in $\Zp$ as well. The series uniqueness argument is given at the start of Section~\ref{secunits}. Its existence and evenness in $k$ follow from Lemmas~\ref{division}, \ref{compat} and~\ref{digit} by the telescoping argument before Lemma~\ref{digit}. In particular $\mathcal Z_p(x,0)=Z_p(x)$.

\begin{thm}[Central value and interpolation]\label{centervalue}
At every odd prime one has the following identity of convergent limits in $\QQ$.
\begin{equation}\label{ave}
 Z_p(0)=\lim_{s\to\infty} Z_p(p^s)
 =\frac{93}{8}p^{8-\ep}\lim_{r\to\infty}
   \frac{1}{p^r}\sum_{\substack{1\le j<p^r\\p\nmid j}}\frac1{j^4}.
\end{equation}
Replacing the last limit by its term at $r\ge1$ gives an error of valuation at least
\[
 2r-\boldsymbol1_{p\in\{3,7\}}+\boldsymbol1_{p\in\{5,31\}},
\]
with equality at $3,7$. For $p\ge11$ and $1\le d\le p-7$ the total degree of $\mathcal Z_p$ modulo $p^d$ is at most $d-1$. In particular $Z_p(1),\ldots,Z_p(d)$ determine $Z_p$ modulo $p^d$.
\hfill\jumpProof{pcenter}
\end{thm}

When $p\ge11$, define
\begin{align*}
 C_s&=\frac{10}{s^5}-\frac{12}{s^4}(H_s-H_{2s})
            +\frac{4}{s^3}(2H_{2s}^{(2)}-H_s^{(2)}),\\
 c_p&=\frac{3}{4p}H_h^{(4)},\qquad
 b_p=-\frac{15}{4p}\sum_{s=1}^h\frac{1}{s^2(p-s)^2}-\frac14\sum_{s=1}^h C_s .
\end{align*}

\begin{thm}[Second digit and exact orders]\label{derivative}
For $p\ge11$ we have $c_p\in\Zp$, $b_p\in p\Zp$, and
\[
 \mathcal Z_p(x,k)\equiv c_p+b_p x\pmod {p^2}.
\]
If $b_p/p$ is a unit then, for every fixed $k\in\Zp$, this function of $x$ maps $\Zp$ bijectively onto $c_p+p\Zp$, and
\[
 v_p\big(\mathcal Z_p(x,k)-\mathcal Z_p(y,k)\big)=1+v_p(x-y).
\]
If also $c_p\equiv0\bmod p$, there is a unique root $x=\xi_p(k)$ in $\Zp$, with $\xi_p$ itself a restricted series. This occurs at $31$ and $37$, where $\xi_p(k)$ reduces to $25$ and $26$, respectively. For either of these primes and all $m\ge1$, $a\ge0$,
\begin{align*}
 v_p(D(m))&=9+8v_p(m)+7v_p(B_m)+v_p(m-\xi_p(0)),\\
 v_p(E(2a+1))&=9+8v_p(2a+1)+7v_p(B_a)+v_p(-a-1/2-\xi_p(0)).
\end{align*}
\hfill\jumpProof{pderivative}
\end{thm}

\begin{thm}[Small primes and critical points]\label{critical}
For $p=3,5$ the map $x\mapsto Z_p(x)$ is a bijection onto $Z_p(0)+p^r\Zp$ with $r=1,2$, respectively. Its differences have valuation $r+v_p(x-y)$. For $p=7,11,337$ there is a unique critical point $\tau$ of $Z_p$ in $\Zp$. For a bijective isometry $u$ of $\Zp$ given by a restricted series one has
\[
 Z_p(x)=Z_p(\tau)+p^r a\,u(x)^2,\qquad u(\tau)=0,
\]
where $(r,a,\tau\bmod p)$ is $(1,3,5)$, $(2,3,6)$ or $(2,14,310)$, respectively.
\hfill\jumpProof{pcritical}
\end{thm}

\section{Proof strategy and dependencies}
The finite identities have a common kernel. In the first argument we sum in the auxiliary direction to obtain positive terms. In the second argument we compare two scales before summing. Removing factors divisible by $p$ gives a discrepancy odd in a centered variable $z$. We divide this discrepancy by a difference operator whose leading multiplier at degree $2j$ is $-32(j+1)$. The companion difference removes the two remainder functions left by this division.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 b/.style={draw,rounded corners=2pt,text width=3.9cm,inner sep=4pt,align=center,font=\small},
 a/.style={b,very thick,fill=black!6},d/.style={b,dashed,draw=citeblue}]
\node[d] (au) at (-4.7,0) {Series parameter\\Guillera \cite[\S4.5]{guillera}};
\node[b] (w) at (0,0) {Finite differences\\Lemma~\ref{wz}};
\node[a] (b) at (4.7,0) {Integer quotients\\Theorem~\ref{divis}};
\node[b] (f) at (-4.7,-1.65) {Unit products\\Lemma~\ref{unit}};
\node[b] (v) at (0,-1.65) {Two-scale identities\\Lemma~\ref{scale}};
\node[b] (s) at (4.7,-1.65) {Coefficient bounds\\Lemma~\ref{slope}};
\node[b] (r) at (-4.7,-3.3) {Reflection\\Lemmas~\ref{transfer}, \ref{ref}};
\node[b] (c) at (0,-3.3) {Compatibility\\Lemma~\ref{compat}};
\node[b] (j) at (4.7,-3.3) {Odd division\\Lemma~\ref{division}};
\node[a] (m) at (-2.35,-5) {Normalized laws\\Theorem~\ref{main}};
\node[b] (g) at (2.35,-5) {First digit\\Lemma~\ref{digit}};
\draw[->,dashed,citeblue] (au)--(w);
\foreach \src/\dst in {w/b,w/v,f/v,v/s,s/j,v/c,j/c,c/g,c/m,f/r,r/m,g/m}
 \draw[->] (\src)--(\dst);
\end{tikzpicture}
\end{center}
Thin boxes are internal steps, shaded boxes are main results, and the dashed source supplies motivation. Lemma~\ref{slope} uses the product estimates of Lemma~\ref{unit}. Lemma~\ref{compat} also uses Lemma~\ref{slope}, and Lemma~\ref{digit} uses the quantitative bounds in Lemma~\ref{division}. The general criterion of Theorem~\ref{eq} and Corollary~\ref{integ} has a separate diagram. Theorem~\ref{centervalue} uses the two exact difference identities of Lemma~\ref{compat}. It leads to the second digit in Theorem~\ref{derivative}, whose inverse construction is also used in Theorem~\ref{critical}.

\section{Two finite differences}
With the conventions on $T,P$ and $c$ above, for integers $x,k\ge0$ put
\begin{align*}
 \bar T(x,k)&=q^{-x} h_x^3
 \left(\frac{c(x+2k)c(x-2k)}{(x+k)!(x-k)!}\right)^2,\\
 L(x,k)&=-8P(-x-1/2,k)=(6x+1)(28x^2+8x+1-16k^2).
\end{align*}
The specialization at $k=0$ recovers the original summands. In Guillera's series \cite[\S4.5]{guillera}, setting the summation index equal to $x-k$ changes the linear forms in the factorials to $x\pm2k$, $x\pm k$ and $x$. This explains the choice of $\bar T$. The ratios in the other direction are obtained by reflection.

Put $z=k+1/2$ and define
\[
 H(x,z)=x^3 q^x h_x^3
 \left(\frac{c(x+k)c(x-k-1)}{(x+2k+1)!(x-2k-1)!}\right)^2,
 \qquad G(x,k)=4xz H(x,z).
\]
For $x\ge1$ let
\[
 \bar G(x,k)=16(x-1/2)^4 q^{1-x}h_{x-1}^3(2k+1)
 \left(\frac{c(x+2k)c(x-2k-2)}{(x+k)!(x-k-1)!}\right)^2
\]
and set $\bar G(0,k)=0$.
\begin{lemma}[Finite boundaries]\label{wz}
Let $\Delta_x,\Delta_k$ be forward differences in the indicated variable. Then
\begin{align}
 \Delta_k(TP)&=-\Delta_x G,\qquad
 \Delta_k(\bar T L)=-\Delta_x\bar G,\label{wzpair}\\
 S_m&=\sum_{0\le2k<m}G(m,k),\qquad V_m=\sum_{0\le k<m}\bar G(m,k)
 \quad(m\ge1).\label{fin}
\end{align}
\end{lemma}
\begin{proof}
With $z=k+1/2$, define
\[
 A_+(x,z)=(x-z)^2(x+2z)^2(x+2z+1)^2,\qquad B_+(x,z)=A_+(x,-z).
\]
The first difference in \eqref{wzpair} follows from the polynomial identity
\begin{align}
 &B_+(x,z)P(x,z+1/2)-A_+(x,z)P(x,z-1/2)\nonumber\\
 &\quad=4z\left[x^4\big((x+1)^2-4z^2\big)^2
 -64(x+1/2)^3(x+1)(x^2-z^2)^2\right].\label{polyid}
\end{align}
It can be verified by collecting the coefficients of $z,z^3,z^5$. Equivalently write $P(x,k)=a+b k^2$, where $a=P(x)$ and $b=-4(3x+1)$. On the left the coefficients of $a,b$ in those three degrees are the columns
\[
 \begin{pmatrix}
 -4x^3(x+1)(3x+1)&x^3(x-1)(x+1)(2x+1)\\
 8x(2x^2+5x+1)&-2x(x-1)(2x+1)(3x^2+x+1)\\
 -32&8x(x-1)(2x+1)
 \end{pmatrix},
\]
which give the displayed right side. To see why \eqref{polyid} suffices, for $x\ge2k$ the adjacent ratios are
\[
 \frac{T(x,k+1)}{T(x,k)}=\frac{B_+}{A_+},\qquad
 \frac{H(x,z)}{T(x,k)}
 =\frac{x^3(x-2z+1)^2}{(x-z)^2(x+2z)^2},
\]
\[
 \frac{H(x+1,z)}{T(x,k)}
 =\frac{64(x+1/2)^3(x^2-z^2)^2}{A_+}.
\]
These formulas include the boundary zeros. For $x<2k$ all four terms of the first difference vanish.

For the second identity substitute $x=-y-1/2$ in the rational functions of $x$ just obtained, with $y\ge k$. This substitution is in the cleared identity and its factors only. In particular it requires no factorials at half-integral arguments. The $k$-ratio becomes
\[
 \frac{\bar T(y,k+1)}{\bar T(y,k)}
 =\left(\frac{(y+2k+1/2)(y+2k+3/2)(y-k)}
 {(y-2k-1/2)(y-2k-3/2)(y+k+1)}\right)^2.
\]
The ratios $8G(x,k)/T(x,k)$ and $8G(x+1,k)/T(x,k)$ become, respectively, $\bar G(y+1,k)/\bar T(y,k)$ and $\bar G(y,k)/\bar T(y,k)$ by the recurrence for $c$. For the second ratio at $y=0$ the factor $(x+1/2)^3$ is zero. Multiplication by $-8$ reverses the sign while the reversed $x$-direction exchanges the two endpoints. If $y<k$ the four terms again vanish. This proves \eqref{wzpair}.

To see the endpoints explicitly, let $U_m(k)=\sum_{x=0}^{m-1}T(x,k)P(x,k)$ and define $\bar U_m(k)$ by replacing $T,P$ with $\bar T,L$. The difference in $x$ sums to its two endpoints, and $G(0,k)=\bar G(0,k)=0$. Thus
\[
 U_m(k)-U_m(k+1)=G(m,k),\qquad
 \bar U_m(k)-\bar U_m(k+1)=\bar G(m,k).
\]
If $2k\ge m$, the factor $1/(x-2k)!$ in every term forces $U_m(k)=0$. If $k\ge m$, the factor $1/(x-k)!$ gives $\bar U_m(k)=0$. Sum the first identity for $0\le k<\lceil m/2\rceil$ and the second for $0\le k<m$. The surviving initial values are $U_m(0)=S_m$ and $\bar U_m(0)=V_m$, giving \eqref{fin}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{divis}]\pt\label{pdivis}
Each term in \eqref{fin} is positive. Write $\ell=2k+1$, $N=2m-1$. After division by $m^3 h_m^3$, the two expressions $G(m,k)$ and $\bar G(m,k)$ are, respectively, the factorial squares in their definitions times
\[
 2m\ell q^m,\qquad 8N\ell q^{1-m},
\]
using $mh_m=(m-1/2)h_{m-1}$. We bound the valuations of the unsquared factorial ratios at each odd prime power $d=p^j$ separately. The contribution at $d$ to $v_p(c(b))$ is $\lfloor(b+(d-1)/2)/d\rfloor$, by counting odd multiples of $d$ in $1,3,\ldots,2b-1$ when $b\ge0$ and using $c(-b)=(-1)^b/c(b)$ otherwise.

For the first ratio put $X=m/d$ and $Y=\ell/d$. For the second put $X=N/(2d)$ and $Y=\ell/(2d)$. The contributions in the numerator are the floors of
\[
 X+Y/2+1/2-\epsilon,\quad X-Y/2+1/2-\epsilon
\]
in the first case and of
\[
 X+2Y+1/2-\epsilon,\quad X-2Y+1/2-\epsilon
\]
in the second, where $\epsilon$ means any sufficiently small positive number. Indeed, before subtracting $\epsilon$ each argument lies in $d^{-1}\mathbb Z$, and the exact shift from the counting formula is $1/d$. The denominator contributions are $\lfloor X+Y\rfloor+\lfloor X-Y\rfloor$ in both cases.

The sum of the numerator floors is at least $\lfloor 2X\rfloor$ unless $2X$ is an integer, when it is at least $2X-1$. The denominator sum is at most $\lfloor2X\rfloor$. Indeed the numerator arguments add to $2X+1-2\epsilon$, and for two real numbers the sum of their floors is either the floor of the sum or one less. Hence a negative contribution can only be $-1$ and requires $2X,X+Y,X-Y$ all integral. This implies $d\mid m,\ell$ in the first case and $d\mid N,\ell$ in the second. More explicitly, write $\delta_d$ for the contribution of these floors to the valuation of one unsquared factorial ratio. Let $b=m$ for the first ratio and $b=N$ for the second. The prefactor has valuation $v_p(b)+v_p(\ell)$, since $2$ and $q$ are units. After squaring the ratio the valuation of the product is
\[
 \sum_{j\ge1}
 \left(2\delta_{p^j}
      +\boldsymbol 1_{p^j\mid b}+\boldsymbol 1_{p^j\mid\ell}\right)\ge0 .
\]
Indeed each negative $\delta_{p^j}$ equals $-1$ and forces both indicators to be one. Replacing $h_m^3$ by $B_m^3$ changes the quotient only by a power of two. Clearing the geometric powers and dividing by the extra factor two in Theorem~\ref{divis} also preserve odd-prime integrality.

Finally let $s(k)$ be the number of ones in the binary expansion of $k$. Each digit $2^i$ contributes $2^i-1$ to $\sum_{j\ge1}\lfloor k/2^j\rfloor$, hence $v_2(k!)=k-s(k)$ and
\[
 v_2(B_k)=2s(k)-s(2k)=s(k).
\]
Passing from $m-1$ to $m$ replaces $v_2(m)$ trailing ones by zeros and adds one new one. For $0\le k<m$ put $d=m-1-k$. Each increment increases the digit sum by at most one, so $v_2(m)+s(m)=1+s(m-1)\le1+s(k)+d$. Each summand in the original cleared sums has valuation at least $7s(k)+8d\ge1+3(1+s(k)+d)$ since $m>1$. For the last inequality the difference is $4s(k)+5d-4$, nonnegative since $k$ and $d$ cannot both be zero. This proves Theorem~\ref{divis}.
\end{proof}

\section{Unit products and scaling}\label{secunits}
Let $\nu$ denote the minimum of coefficient valuations, with $\nu(0)=+\infty$. In several variables we work with restricted power series, meaning that coefficients tend to zero as total degree tends to infinity. For any series over $\QQ$ of this kind multiplying by a single power of $p$ suffices to clear its denominators. Sums, products and substitutions of integral affine forms are continuous for the coefficient norm, by polynomial approximation. Evaluation at all sufficiently large positive integers determines such a one-variable series. Indeed these integers are dense in $\Zp$, and a nonzero series cannot vanish at every positive power of $p$ by dominance of its first nonzero term near zero. We apply the same argument successively in each variable.

\subsection{Factoring the unit parts}
Set $\omega=(p-1)!$ and
\[
 g(y)=\prod_{j=1}^{p-1}(1+py/j)
 =\prod_{j=1}^h\left(1+\frac{p^2 y(y+1)}{j(p-j)}\right).
\]
For integers $b\ge0$ let $F(b)=\sum_{i=0}^{b-1}\log g(i)$, and write $l=\log 4^{1-p}$. The logarithms here are the power series at one. Their arguments belong to $1+p\Zp$. We use the exponential on $p\Zp$ and also on restricted series in $p\R$, where convergence follows from $v_p(j!)\le j/(p-1)$.
\begin{lemma}\label{unit}
One has $F\in p\R$, $F(-x)=-F(x)$ and, for nonnegative integers $b$,
\begin{align}
 (pb)!/b!&=(p\omega)^b\exp F(b),\nonumber\\
 c(pb)/c(b)&=(p\omega)^b\exp\big(bl+F(2b)-F(b)\big),\label{fact}\\
 h_{pb}/h_b&=\ph(b),\qquad
 \ph(x)=\exp\big(xl+F(2x)-2F(x)\big).\nonumber
\end{align}
For $a=b+1/2$ one also has
\begin{equation}\label{hf}
 \left(\frac{c(pa-1/2)}{c(a-1/2)}\right)^2
 =\chi p^{2a-1}\omega^{2a}\exp(2F(a)).
\end{equation}
For $p\ge11$, the degree of $F$ modulo $p^d$ is at most $d-1$ for $1\le d\le9$.
\end{lemma}
\begin{proof}
The paired product gives a useful expansion
\begin{align}
 F(b)&=\sum_{t\ge1}\gamma_t S_t^*(b),\qquad
 S_t^*(b)=\sum_{i=0}^{b-1}(i^2+i)^t,\nonumber\\
 \gamma_t&=\frac{(-1)^{t-1}p^{2t}}t\sum_{j=1}^h\frac1{(j(p-j))^t}.
 \label{log}
\end{align}
The summation polynomial $S_t^*$ has degree $2t+1$ and valuation at least $-\lfloor\log_p(2t+1)\rfloor$. In fact falling factorials form a monic integral basis, and summing the falling factorial of degree $j$ from $0$ to $b-1$ gives the next one at $b$ divided by $j+1$. Also
\[
 v_p(\gamma_t)\ge 2t-v_p(t)+\boldsymbol1_{p-1\nmid 2t}.
\]
For the extra unit of valuation, pair $j,p-j$ and note that
\[
 2\sum_{j=1}^h\frac{1}{(j(p-j))^t}
 \equiv (-1)^t\sum_{j=1}^{p-1}j^{-2t}\pmod p.
\]
If $p-1\nmid 2t$, multiplying the residues by a generator of $\F_p^\times$ multiplies the last sum by a scalar different from one, while permuting the summands. Thus the sum vanishes. For clarity, after allowing the denominators of $S_t^*$ the lower bound is
\[
 2t-v_p(t)-\lfloor\log_p(2t+1)\rfloor.
\]
At $t=1$ this is at least one. For $t\ge2$ use $v_p(t)\le\lfloor\log_3(2t+1)\rfloor$ so it is bounded below by $2t-2\lfloor\log_3(2t+1)\rfloor$. The latter starts at two, never decreases and tends to infinity. This proves restricted convergence and $F\in p\R$. For $t=1,2,3$ finite differencing gives
\begin{align}
 S_1^*&=(b^3-b)/3,\qquad S_2^*=b^5/5-b^3/3+2b/15,\nonumber\\
 S_3^*&=b^7/7-2b^5/5+b^3/3-8b/105 .\label{first}
\end{align}
Each follows by subtracting successive values and checking the value at zero. For $p\ge11$ and $1\le t\le4$ the summands in \eqref{log} have valuation at least $2t+1$. At $t=5$ the bound is at least nine. For $t\ge6$ the lower bound $2t-2\lfloor\log_{11}(2t+1)\rfloor$ is at least nine. This proves the degree assertion.

For completeness, the bound at $t\ge6$ follows since $2t-2\lfloor\log_{11}(2t+1)\rfloor$ is nondecreasing and equals ten at six. The relation $F(x+1)-F(x)=\log g(x)$ and $g(-1-x)=g(x)$ give the oddness of $F$ by iteration and continuation. In each block of the factorial, removal of the multiple of $p$ leaves $\omega g(i)$, where $i$ is the block index. Thus
\[
 (pb)!=p^b b!\prod_{i=0}^{b-1}\omega g(i)=(p\omega)^b b!\exp F(b).
\] The second follows by $c(b)=(2b)!/(4^b b!)$ and the third by division. Explicitly the logarithm contributed by the ratio of the two factorials is $F(2b)-F(b)$, and $4^{(1-p)b}$ contributes $bl$. To prove \eqref{hf}, use $2F(1/2)=\log g(-1/2)$ and $g(-1/2)=\chi c(h)^2/\omega$ for $b=0$. Increasing $a$ by one multiplies the unsquared ratio on the left by
\[
 \frac{\prod_{j=0}^{p-1}(pa+j)}a=p\omega g(a),
\]
which proves the formula.
\end{proof}

\subsection{The discrepancy in two directions}
For the two sums $\mathcal L_n(k)$ and $\D_n(k)$ defined in the introduction, we use the following identities initially for $n\ge2k+3$, $k\ge0$. On this set the factors by which we divide are nonzero. The expressions on the right are restricted in the two indicated variables. When we normalize a difference by $T(n,k)$ or $H(n,z)$, statements about continuation concern only that normalized difference.
\begin{lemma}\label{scale}
With $x=n$, $z=k+1/2$ one has
\begin{align}
 \Delta_n\D_n(k)&=T(n,k)\,D_*(x,k),&
 -\Delta_k\D_n(k)&=H(n,z)\,V_*(x,z).\label{discr}
\end{align}
The first coefficient is even in $k$, the second odd in $z$. We specify $\Phi,U$ by exponentiating the following elements of $p\Zp\langle x,k\rangle$ and $p\Zp\langle x,z\rangle$, respectively.
\begin{align*}
 \log\Phi(x,k)
 &=4xl+3(F(2x)-2F(x))\\
 &\quad+2\sum_{\sigma=\pm1}
 \big[F(2x+2\sigma k)-F(x+\sigma k)-F(x+2\sigma k)\big],\\
 \log U(x,z)
 &=3(F(2x)-2F(x))
 +2\sum_{\sigma=\pm1}\big[F(x+\sigma z)-F(x+2\sigma z)\big].
\end{align*}
Then
\begin{align}
 D_*(x,k)&=\Phi(x,k)\sum_{i=0}^{p-1} q^i P(px+i,pk)
 \left(\frac{(px+1/2)_i}{(px+1)_i}\right)^3 \nonumber\\
 &\qquad\quad\times\prod_{\sigma=\pm1}
 \left(\frac{(p(x+\sigma k)+1/2)_i}{(p(x+2\sigma k)+1)_i}\right)^2
 -p^3P(x,k),\label{dstar}\\
 \frac{V_*(x,z)}{4x}
 &=p^3 z(U(x,z)-1)
 +p^6 U(x,z)\sum_{s=1}^h\big[J_s(x,z)-J_s(x,-z)\big],\label{vstar}
\end{align}
where $y^{\underline j}=y(y-1)\cdots(y-j+1)$ and
\begin{align}
 J_s(x,z)&=(x+z)^2(x-2z)^2 (s+pz) \nonumber\\
 &\quad\times\left(
 \frac{(1+p(x+z))_{s-1}(p(x-2z)-1)^{\underline{2s-1}}}
 {(p(x-z)-1)^{\underline{s}}(1+p(x+2z))_{2s}}\right)^2.\label{js}
\end{align}
In particular $V_*/x$ is restricted. For $p\ge11$, the total degree of $D_*$ modulo $p^9$ is at most eight.
\end{lemma}
\begin{proof}
From \eqref{fact}, $T(pn,pk)/T(n,k)=\Phi(x,k)$. The factor $4xl$ combines $q^{(p-1)x}$ with the seven factors $4^{(1-p)x}$ from the half factorials. Taking the next $i$ ratios proves \eqref{dstar}.

For the vertical direction the relevant factorials are centered at $z$. In $H(x,z)$ their ratio before squaring is
\[
 \frac{c(x+z-1/2)c(x-z-1/2)}{(x+2z)!(x-2z)!}.
\]
Thus \eqref{hf} and \eqref{fact} imply $H(px,pz)/H(x,z)=pU(x,z)$. Indeed after squaring the ratios, the two numerator factors contribute $p^{4x-2}\omega^{4x}$ times the exponential, whereas the denominator contributes $(p\omega)^{4x}$. The factor $x^3$ supplies $p^3$ and the geometric part cancels the remaining power of four.

Summing the $p$ vertical differences of \eqref{wzpair} uses $H(px,pz+s)$ for $-h\le s\le h$. Indeed the successive differences telescope to
\[
 -\Delta_k\D_n(k)=
 \sum_{s=-h}^h 4px(pz+s)H(px,pz+s)-p^3\,4xzH(x,z),
\]
since $pk+i+1/2=pz+i-h$ for $0\le i<p$. The central term minus the lower-scale boundary gives $4p^3xzH(x,z)(U(x,z)-1)$. For $1\le s\le h$,
\[
 \frac{H(px,pz+s)}{H(px,pz)}
 =\left(\frac{(p(x+z))_s(p(x-2z))^{\underline{2s}}}
 {(p(x-z)-1)^{\underline{s}}(1+p(x+2z))_{2s}}\right)^2.
\]
Extract the first factor in each numerator and multiply by $pz+s$. This gives $p^4 J_s(x,z)$. Evenness of the factorial expression for $H$ in $z$ gives the negative shift after reflection. Together with the factor $p^2$ from $px$ and $H(px,pz)$ this yields \eqref{vstar}.

All denominators in \eqref{dstar} and \eqref{js} are units since $i,2s<p$. Affine factors in the scaled variables have coefficient valuation at least their degree, including their inverses at unit constant terms. For $p\ge11$ the degree bound of Lemma~\ref{unit} applies to the exponent of $\Phi$. It is preserved by exponentiation modulo $p^9$, since $j!$ is a unit for $j\le8$ and $j-v_p(j!)\ge9$ for $j\ge9$. This proves the last assertion.
\end{proof}

\section{Division and its precision}
For a series in $x,z$ we say that it has slope greater than $\lambda$ in $z$ if for some $\eta>\lambda$ and constant $c$ the coefficients satisfy
\[
 \nu([z^d]f)\ge\eta d-c\qquad(d\ge0),
\]
where $\nu$ is applied to the entire series in $x$. This bound is preserved by sums, products and integral translations in either variable, with the smaller exponent and adjusted constants. For translations this follows by the binomial theorem since no coefficient of degree below $d$ contributes in degree $d$.

\begin{lemma}\label{slope}
Both $D_*$ in $k$ and $V_*/x$ in $z$ have slope greater than $1/(p-1)$. Furthermore
\begin{align}
 U(x,0)&\equiv1\pmod {p^3},&
 \nu([z^2]U)&\ge3,&
 \nu([z^{2r}]U)&\ge r+3\quad(r\ge2).\label{ubounds}
\end{align}
Modulo $p^6$, the coefficient of $z^4$ in $U$ is a multiple of $x$ by a constant.
\end{lemma}
\begin{proof}
For $t\ge4$ the summand $\gamma_t S_t^*$ of \eqref{log} has valuation at least $t+2$ at three and $t+3$ for $p\ge5$. In fact
\[
 2t-v_p(t)-\lfloor\log_p(2t+1)\rfloor
\]
suffices. For $4\le t\le8$ this follows by substitution, treating the possible divisors of $t$ separately. For $t\ge9$ use $2\log_3(2t+1)\le t-2$ or $2\log_5(2t+1)\le t-3$, respectively. These real inequalities follow at nine and persist by differentiation. The original bound divided by $2t$ tends to one.

Each such summand contributes only even powers up to $2t$ in $z$ or $k$ to the two exponents. In $\log U$ the coefficient of $z^{2r}$ additionally contains $1-4^r$, divisible by three. Its contribution for $r\ge1$ therefore has valuation at least $t+3$ at every odd prime. To check $t=1,2,3$, the coefficient of $b^j$ in $S_t^*$ contributes to $[z^{2r}]\log U$ with multiplier
\[
 4\gamma_t\binom j{2r} x^{j-2r}(1-4^r).
\]
Using \eqref{first} gives the following lower bounds, where dashes denote zero contributions.
\[
\begin{array}{c|ccc}
 &z^2&z^4&z^6\\\hline
 t=1&3&-&-\\
 t=2&3&5&-\\
 t=3&3&6&6
\end{array}
\]
For instance, in the second row the $z^4$ multiplier after division by five contains $1-16=-15$, supplying a factor at both three and five. In the third row the $z^6$ multiplier after division by seven contains $1-64=-63$, and for $z^4$ the factors $\binom74/7$ and $\binom54/5$ are integral. At three $v_3(\gamma_3)\ge5$ and $1-16$ adds the sixth power. At other primes $v_p(\gamma_3)\ge6$. Only the $b^5$ term for $t=2$ can survive for $z^4$ modulo $p^6$, and its dependence on $x$ is linear. The constant term $\log U(x,0)=3(F(2x)-2F(x))$ has valuation at least three. At three the first summand of $F$ has cubic coefficient $\gamma_1/3$ and multiplication by $3(2^3-2)$ supplies the required valuation. The linear coefficient cancels.

These bounds give \eqref{ubounds} also after exponentiation. In degree $2r$ a product of $j\ge2$ positive-degree factors, divided by $j!$, has valuation at least $r+2j-v_p(j!)\ge r+4$. This also preserves the assertion on the fourth coefficient.

For strict slope, consider either $\log U$ or $\log\Phi$. For $t=1,2,3$, the contributions to positive even degrees at most $2t$ have valuation at least $3,3,4$, respectively. For $\log U$ these bounds were just obtained. For $\log\Phi$, at $t=1$ the coefficient of $k^2$ is $36 x\gamma_1/3$ and at $t=2,3$ the raw summand bound above already suffices. To check the strict inequality at the smallest allowed prime, subtract $1/(p-1)$ from the valuation bound and divide by $2t$. At three these three lower bounds are $5/4$, $5/8$ and $7/12$, all strictly greater than $1/2$. Increasing $p$ strengthens the comparison. For $t\ge4$ use the lower bounds $t+2$ and $t+3$ and the limiting ratio one. Hence a common $\eta>1/(p-1)$ exists such that all positive-degree coefficients in the two exponents have valuation at least $\eta d+1/(p-1)$ in degree $d$. The exponential has valuation at least $\eta d$ there by $v_p(j!)\le j/(p-1)$, with its constant factor a unit. The remaining rational factors in \eqref{dstar} and \eqref{js} have slope at least one up to a constant shift in degree, by expansion of the unit denominators. This proves the lemma.
\end{proof}

\subsection{The odd operator}
Put
\begin{align*}
 A_-(x,z)&=(x-z)^2(x+2z)^2(x+2z-1)^2,\qquad
 B_-(x,z)=A_-(x,-z),\\
 \mathcal V Q(x,z)&=A_-(x,z)Q(x,z-1/2)-B_-(x,z)Q(x,z+1/2).
\end{align*}
This maps even series in $k$ to odd series in $z$. It corresponds to the boundary
\[
 K(x,k)=x^3(x^2-4k^2)^2,\qquad N(x,k)=K(x,k)T(x,k).
\]
Indeed $N(x,k)=A_-(x,z)H(x,z)$ and $N(x,k+1)=B_-(x,z)H(x,z)$ by the factorial ratios.

\begin{lemma}\label{division}
There is an even restricted series $Q(x,k)=x\,Q_1(x,k)$ and there are restricted functions $a(x),b(x)$ such that
\begin{equation}\label{res}
 V_*=\mathcal V Q+z a(x)+z^3 b(x).
\end{equation}
Here $Q_1$ has slope greater than $1/(2(p-1))$ in $k$, and for some constant $\alpha\in\Zp$ one has
\begin{equation}\label{aff}
 Q_1(x,k)\equiv \frac34p^7\sum_{s=1}^h s^{-4}+p^8\alpha x\pmod{p^9}.
\end{equation}
\end{lemma}
\begin{proof}
Divide $V_*/x$ before multiplying back by $x$. The leading term of $\mathcal V(k^{2j})$ is $-32(j+1) z^{2j+5}$, as is seen from the terms $16z^6-16z^5$ in $A_-$. Divide an odd monomial of degree $2m+5$ by descending through $j=m,\ldots,0$. The total possible loss in any coefficient is $v_p((m+1)!)$, since all other operations are integral. The quotient has degree at most $2m$ and the remainder is in the span of $z,z^3$. By Lemma~\ref{slope} the terms after division have valuation at least
\[
 \eta(2m+5)-c-\frac{m+1}{p-1}
\]
for some $\eta>1/(p-1)$. This tends to infinity and proves the asserted slope for the quotient by summing contributions from $m\ge j$ to degree $2j$. The construction converges in the coefficient norm and yields \eqref{res}.

We now show that all monomials with $m\ge1$ contribute zero to the quotient modulo $p^9$. In \eqref{vstar} the central contribution to degree $2m+5$ has valuation at least $3+(m+2)+3=m+8$ by \eqref{ubounds}. For the other terms, after a factor $p^6$ has been removed, the degree-four polynomial in \eqref{js} leaves a required $z$-degree of at least $2m+1$ from $U$ and the scaled rational factors. If the constant term of $U$ is used, the valuation is at least $2m+1$. If $[z^{2r}]U$ with $r>0$ is used, the bound is at least
\[
 r+2+\max(0,2m+1-2r)\ \ge\ m+3 .
\]
After restoring $p^6$ each bound suffices because $v_p((m+1)!)\le\lfloor m/2\rfloor$ for odd $p$, and $m\ge1$.

It remains to divide the fifth coefficient by $-32$. Its central contribution in $V_*/x$ is a constant times $p^8x$ modulo $p^9$ by the last assertion on $[z^4]U$ in Lemma~\ref{slope}. In the other terms we may put $U=1$ since $U-1\in p^3\Zp\langle x,z\rangle$. By \eqref{js} each $J_s$ is a homogeneous quartic times a function of $px,pz$ with integral coefficients. Only the linear and quadratic terms of that function can contribute to $z^5$ modulo $p^3$. The quadratic terms give multiples of $p^2 x$, while the linear terms are determined by evaluation at $x=0$. At that point the factors cancel to give
\[
 J_s(0,z)=4z^4(s+pz)
 \left(\frac{1}{(s+pz)\,2(s+pz)}\right)^2=\frac{z^4}{(s+pz)^3}.
\]
It follows that $[z^5](V_*/x)$ at $x=0$ equals $-24p^7\sum_{s=1}^h s^{-4}$. Division by $-32$ gives \eqref{aff}.
\end{proof}

\section{Commuting the two differences}
We prove that both remainders in \eqref{res} are zero. This is where the two directions in the finite pair matter. The degree loss in the first division still leaves enough convergence to control the second one.

\begin{lemma}\label{compat}
With $Q$ as above, the following identity holds in the restricted-series ring:
\begin{align}
 D_*(x,k)
 &=64(x+1/2)^3\big((x+1/2)^2-k^2\big)^2 Q(x+1,k)
       -K(x,k)Q(x,k).\label{hc}
\end{align}
Moreover $a=b=0$ in \eqref{res}.
\end{lemma}
\begin{proof}
For $n\ge2k+3$ put $\widehat\D_n(k)=\D_n(k)-N(n,k)Q(n,k)$. Use \eqref{discr} and the ratios of $N$ to get
\[
 -\Delta_k\widehat\D_n(k)=H(n,z)Y(n,z),\qquad
 \Delta_n\widehat\D_n(k)=T(n,k)C(n,k),
\]
where $Y(x,z)=za(x)+z^3b(x)$ and $C$ is the left side minus the right side of \eqref{hc}. For the second identity, the ratio $N(n+1,k)/T(n,k)$ cancels the three denominator factors of the adjacent $T$-ratio, giving precisely the first coefficient in \eqref{hc}. Commuting the differences, dividing by $T(n,k)$ and clearing $A_+$ gives
\begin{align}
 &B_+(x,z)C(x,z+1/2)-A_+(x,z)C(x,z-1/2)\nonumber\\
 &\quad=x^3\big((x+1)^2-4z^2\big)^2Y(x,z)
       -64(x+1/2)^3(x^2-z^2)^2Y(x+1,z).\label{compatibility}
\end{align}
We may start the derivation at $n\ge2k+5$ to allow every shift. For each $k$ the identity holds for every sufficiently large $n$, and we then continue in $k$. Thus \eqref{compatibility} holds as an identity of restricted series.

We next show that $C$ has degree at most two in $k$. It is even and has slope greater than $1/(2(p-1))$ by Lemmas~\ref{slope} and~\ref{division}. For $k^{2j}$ the left operator of \eqref{compatibility} has coefficient $32(j-1)$ at $z^{2j+5}$ and no higher powers, by the leading terms $16z^6+16z^5$ of $A_+$. The right side has degree at most seven. Write $C=\sum_{j\ge0} C_j(x)k^{2j}$. For fixed $j\ge2$ and $M\ge j$, compare coefficients starting at $z^{2M+5}$ and descend to $z^{2j+5}$. Each $C_i$, $j\le i\le M$, is determined by higher coefficients with one division by $32(i-1)$. Hence
\[
 \nu(C_j)\ \ge\ \inf_{i>M}\nu(C_i)-v_p((M-1)!).
\]
More explicitly, for some $\eta'>1/(2(p-1))$ we have $\nu(C_i)\ge 2\eta'i-c'$ for one constant $c'$. Thus the preceding lower bound is at least
\[
 \big(2\eta'-(p-1)^{-1}\big)M+2\eta'+(p-1)^{-1}-c',
\]
which tends to infinity. Therefore $C_j=0$ for every $j\ge2$.

The term in degree seven now vanishes on the left since the multiplier at $j=1$ is zero. We obtain
\[
 16x^3 b(x)=64(x+1/2)^3 b(x+1).
\]
Putting $x=0$ gives $b(1)=0$, and successive positive integers give $b=0$ identically. Write $C(x,k)=c(x)+d(x)k^2$. Compare the coefficients of $z,z^3,z^5$ in \eqref{compatibility} with all terms moved to the left. The first two columns of the resulting matrix on $(c,d,a(x),a(x+1))$ are the displayed columns in the proof of Lemma~\ref{wz}. The last two are
\[
 \begin{pmatrix}
 -x^3(x+1)^4 & 8x^4(2x+1)^3\\
 8x^3(x+1)^2 & -16x^2(2x+1)^3\\
 -16x^3 & 8(2x+1)^3
 \end{pmatrix}.
\]
Expansion along column three of the first three columns gives the determinant
\[
 -64 x^4(x-1)^4(x+1)(2x+1)^4 .
\]
Hence over the fraction field the kernel is a line. By \eqref{polyid} it is spanned by
\[
 \big(P(x),-4(3x+1),4x,4(x+1)\big).
\]
Since $a(x)$ is divisible by $x$ by construction, the scalar $t(x)=a(x)/(4x)$ is restricted. The fourth coordinate gives $t(x+1)=t(x)$ after cancelling $4(x+1)$ in characteristic zero. Iteration gives $t(m)=t(0)$ for every nonnegative integer $m$. Uniqueness of continuation then gives $t(x)=t(0)$ in $\R$.

Finally $U(0,z)=1$ by oddness of $F$. In \eqref{vstar} at $x=0$ the other terms are divisible by $z^4$. Both $A_-(0,z)$ and $B_-(0,z)$ are divisible by $z^4$ as well. Divide \eqref{res} by $x$, evaluate at $x=0$ and take the coefficient of $z$. This gives $4t(0)=0$. Therefore $t=0$, proving $a=0$ and $C=0$.
\end{proof}

\subsection{The normalized digit}
The horizontal identity in \eqref{discr} holds whenever $n\ge2k$, since the factorial arguments in $T(n,k)$ are nonnegative and $T(n,k)\ne0$. At $n=2k$ both $\D_{2k}(k)$ and $N(2k,k)$ vanish. The first sum at each scale stops before the first admissible index, and the factor $(n^2-4k^2)^2$ vanishes. By Lemma~\ref{compat}, summing the horizontal difference now gives $\D_n(k)=N(n,k)Q(n,k)$ for $n\ge2k$. For $n>2k$ division by $n^4(n^2-4k^2)^2T(n,k)$ leaves $Q_1(n,k)$, since $Q(n,k)=nQ_1(n,k)$. Thus the series required in the introduction is
\[
 \mathcal Z_p(x,k)=p^{-\ep}Q_1(x,k),
\]
with integrality proved in the next lemma. In particular, at $k=0$ we have
\begin{equation}\label{dfull}
 D(m)=m^7 u_m Q(m,0)=m^8 u_m Q_1(m,0)\qquad(m\ge1)
\end{equation}
by summation from zero.

\begin{lemma}\label{digit}
For every odd prime one has
\[
 Q_1(x,k)\in p^{\ep}\Zp\langle x,k\rangle,\qquad
 p^{-\ep}Q_1(x,k)\equiv\cp\pmod p .
\]
\end{lemma}
\begin{proof}
First suppose $p\ge7$. Write $J=\sum_{s=1}^h s^{-4}$ and $K_5=\sum_{s=1}^h s^{-5}$. Pair terms of $\sum_{j=1}^{p-1}j^{-4}$ once using $s,p-s$ and once using $2s,p-2s$. Each pairing covers every index once, since the second pairing lists the even indices and their odd complements. For any such unit $t$,
\[
 t^{-4}+(p-t)^{-4}
 =t^{-4}\big[1+(1-p/t)^{-4}\big]
 \equiv 2t^{-4}+4pt^{-5}\pmod{p^2}.
\]
Summing first at $t=s$ and then at $t=2s$ gives
\[
 2J+4pK_5\equiv J/8+pK_5/8\pmod{p^2}.
\]
For $\beta=\B_{p-5}$ the finite power sum gives
\[
 K_5\equiv \frac{\B_{p-5}(h+1)-\beta}{p-5}
 \equiv-6\beta\pmod p.
\]
Here the Bernoulli polynomials are defined by multiplying the generating function by $e^{Xt}$. Taking a difference in $X$ gives the power sum, and setting $X=1/2$ yields $\B_j(1/2)=(2^{1-j}-1)\B_j$. Their coefficients through degree $p-5$ are $p$-integral by the generating recursion. Thus $15J\equiv-31pK_5\pmod{p^2}$ and $(3/4)J\equiv(93/10)p\beta\pmod{p^2}$.

By \eqref{aff} it remains to eliminate the linear coefficient $\alpha\bmod p$. For $p\ge11$, $D_*$ has total degree at most eight modulo $p^9$ by Lemma~\ref{scale}. The right side of \eqref{hc} has homogeneous part of degree nine modulo $p^9$ equal to
\[
 p^8\alpha x^5\big[64(x^2-k^2)^2-(x^2-4k^2)^2\big].
\]
Its coefficient at $x^9$ is $63p^8\alpha$, which forces $\alpha\equiv0\pmod p$.

At $p=3$ the constant term in \eqref{aff} is $3^8/4$, and at $p=7$ the preceding harmonic calculation gives $7^8\cdot4$ modulo $7^9$. Evaluate \eqref{dfull} at $m=1$ with $u_1=1/2$. The original sums give
\[
 \frac{2(S_3-3^3)}{3^8}=\frac{91}{256}\equiv1\pmod3,\qquad
 \frac{2(S_7-7^3)}{7^8}=\frac{33309657457367}{8589934592}\equiv4\pmod7 .
\]
These two evaluations at $x=1$ eliminate $\alpha$ at both primes. At $p=5$ only the constant modulo $p^8$ is needed. Its quotient by $5^7$ is $(3/4)(1+1/16)=51/64\equiv4\pmod5$. This proves the lemma.
\end{proof}

\section{Reflection and the half truncation}
For a unit $w\in\Zp^\times$ set $t_k(w)=w^k h_k^7$. The functions in this section are univariate. The powers of elements of $1+p\Zp$ with variable exponent are defined by exponentiating their logarithms.
\begin{lemma}\label{transfer}
At every odd prime the function $\ph$ of Lemma~\ref{unit} satisfies
\begin{equation}\label{phi}
 \ph(b)=h_{pb}/h_b,\qquad \ph(-b-1/2)=\chi h_{pb+h}/h_b
 \qquad(b\ge0).
\end{equation}
With $\Phi_w(x)=(w^{p-1})^x\ph(x)^7$ and
\[
 b_i(y)=\left(\frac{(1/2+y)_i}{(1+y)_i}\right)^7,\qquad
 \T_w f(x)=\Phi_w(x)\sum_{i=0}^{p-1} w^i b_i(px)f(px+i),
\]
one has $\T_w\R\subset\R$ and
\[
 t_k(w)\T_w f(k)=\sum_{i=0}^{p-1}t_{pk+i}(w)f(pk+i).
\]
Furthermore for $p\ge11$,
\[
 \deg(\T_w f\bmod p^d)\le d-1\qquad(1\le d\le9).
\]
In particular $A_0=\T_q P_0-p^3P_0$.
\end{lemma}
\begin{proof}
Oddness of $F$ gives $\ph(-x)=1/\ph(x)$. From $2F(1/2)=\log g(-1/2)$ and $g(-1/2)=\chi h_h/4^h$ we obtain $\ph(1/2)=\chi/h_h$ since $4^{-h}\equiv1\pmod p$. Cancelling adjacent factors of $h_{pb}/h_b$ and continuing gives
\[
 \frac{\ph(x+1)}{\ph(x)}
 =\frac{\prod_{0\le i<p,\,i\ne h}(px+1/2+i)}{\prod_{j=1}^{p-1}(px+j)}.
\]
At $x=b+1/2$, the numerator contains the integers $pb+h+1,\ldots,pb+p+h$ except $p(b+1)$. The denominator contains the half-integers $pb+h+3/2,\ldots,pb+p+h-1/2$. Reinserting the missing initial half-integer $pb+h+1/2=p(b+1/2)$ and the missing integer $p(b+1)$ shows that the right side is
$(h_{pb+h}/h_{p(b+1)+h})(b+1/2)/(b+1)$, giving \eqref{phi}. The transfer uses only unit denominators. Its identity follows by the ratios of successive terms. The degree bound follows from Lemma~\ref{unit} as for \eqref{dstar}, since the coefficient of $x^j$ in $f(px+i)$ is divisible by $p^j$.
\end{proof}
Write $\rho f(x)=f(-x-1/2)$ and $w'=q^{-1}$. For $a\ge0$ let $v_j=0$ for $j<0$ when a centered block meets the negative indices.
\begin{lemma}[Reflection]\label{ref}
For every odd prime and $f\in\R$ one has
\begin{align}
 v_a(\rho\T_q f)(a)
 &=\chi\sum_{j=pa-h}^{pa+h}v_j(\rho f)(j),\label{cent}\\
 E_0(2a+1)&=-8\chi\sum_{j=0}^a v_j(\rho A_0)(j).\label{esum}
\end{align}
If $\J_w f=w(x+1/2)^7 f(x+1)-x^7 f(x)$, then
\[
 \rho\J_q f=q\,\J_{w'}\big(f(1/2-x)\big),\qquad
 \rho\T_q f-\chi\T_{w'}\rho f\in\J_{w'}(p^7\R).
\]
\end{lemma}
\begin{proof}
At $x=-a-1/2$ the initial factor $v_a\Phi_q(x)$ is $\chi v_{pa+h}$ by \eqref{phi}. Indeed $(q^{p-1})^{-1/2}=q^{-h}$ because $q$ is a square and the square root chosen by the exponential reduces to one. The $i$th ratio is
\[
 q^i b_i(-pa-p/2)=q^i\prod_{\ell=0}^{i-1}
     \left(\frac{pa+h-\ell}{pa+h-1/2-\ell}\right)^7 .
\]
It gives exactly the backward steps from $v_{pa+h}$, including the first zero if that boundary is reached. The argument of $f$ is $-(pa+h-i)-1/2$. This proves \eqref{cent}. As $\rho P_0=-L_0/8$, summing adjacent centered blocks proves \eqref{esum}. Substitution proves the identity for $\rho\J_q$.

For the last statement put $G=\rho f$ and
\[
 V(a)=\sum_{i=h+1}^{p-1}v_{pa+i}G(pa+i).
\]
The difference between the centered and ordinary blocks, before division by $v_a$, is $V(a-1)-V(a)$ with $V(-1)=0$. For each such $i$ the numerator of $b_i(px)$ contains $p^7(x+1/2)^7$. Factoring this out in the expression for $V(a)/v_a$ gives
\[
 V(a)=p^7(a+1)^7 v_{a+1} H(a+1)
\]
for some $H\in\R$, by translation and the ratio $v_{a+1}/v_a=w'(a+1/2)^7/(a+1)^7$. Thus the difference divided by $v_a$ is $-p^7\J_{w'}H(a)$. Multiplication by $\chi$ and uniqueness of continuation prove the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]\pt\label{pmain}
Set $Z_p(x)=Q_1(x,0)/p^{\ep}$, where $Q_1$ is given by Lemma~\ref{division}. Lemma~\ref{digit} proves its integrality and residue. Equation~\eqref{dfull} proves the first formula. Specialize $P_0=P$, $L_0=L$. Subtract successive values of \eqref{dfull} and use $u_{m+1}/u_m=q(m+1/2)^7/(m+1)^7$. The same finite difference at $m=0$ holds with the empty sum defined to be zero. By uniqueness of restricted continuation this yields
\[
 A_0=\J Q_0,\qquad Q_0(x)=Q(x,0)=p^{\ep}x Z_p(x).
\]
Use \eqref{esum} and $\rho\J Q_0=q\J_{q^{-1}}(Q_0(1/2-x))$ from Lemma~\ref{ref}. For $f(x)=Q_0(1/2-x)$ the ratio $v_{j+1}/v_j=q^{-1}(j+1/2)^7/(j+1)^7$ gives
\[
 v_j\J_{q^{-1}}f(j)=(j+1)^7v_{j+1}f(j+1)-j^7v_j f(j).
\]
Sum over $0\le j\le a$. The lower term vanishes at $j=0$. At the upper end $f(a+1)=Q_0(-a-1/2)$ and $q(a+1)^7v_{a+1}=(a+1/2)^7v_a$. Hence
\begin{align*}
 E(2a+1)
 &=-8\chi q(a+1)^7v_{a+1} Q_0(-a-1/2)\\
 &=8\chi p^{\ep}(a+1/2)^8 v_a Z_p(-a-1/2).
\end{align*}
The minus sign cancels against the argument of the linear factor of $Q_0$. Finally $8(a+1/2)^8=(2a+1)^8/32$, which gives the second formula in Theorem~\ref{main}.
\end{proof}

\section{The criterion for general weights}
In this part $p\ge11$. We give a test for the existence of a univariate telescoping identity of the kind just obtained from the two-variable construction. Its necessity uses the full strength of the normalized denominator. First the transfer acts on a seven-dimensional space, and then a determinant controls the loss of precision under iteration.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 b/.style={draw,rounded corners=2pt,text width=3.9cm,inner sep=4pt,align=center,font=\small},
 a/.style={b,very thick,fill=black!6}]
\node[b] (r) at (-4.7,0) {Reflection\\Lemma~\ref{ref}};
\node[b] (t) at (0,0) {Transfer\\Lemma~\ref{transfer}};
\node[b] (k) at (4.7,0) {Moment determinant\\Lemma~\ref{det}};
\node[b] (q) at (0,-1.65) {Remainder space\\Lemma~\ref{quot}};
\node[b] (s) at (4.7,-1.65) {Inverse estimate\\Lemma~\ref{inverse}};
\node[a] (g) at (0,-3.30) {Dilation laws\\Theorem~\ref{eq}};
\node[b] (l) at (4.7,-3.30) {Growth criterion\\Lemma~\ref{growth}};
\node[a] (v) at (2.32,-4.95) {Divisibilities\\Corollary~\ref{integ}};
\foreach \src/\dst in {t/r,t/q,k/s,q/s,r/g,q/g,s/g,s/l,l/v,g/v}
 \draw[->] (\src)--(\dst);
\end{tikzpicture}
\end{center}
The nodes have the same conventions as before. Lemma~\ref{inverse} also uses the coefficient bounds of Lemma~\ref{transfer} directly, and Corollary~\ref{integ} uses the conjugation from Lemma~\ref{ref}.

\subsection{A determinant over the prime field}
The key to the converse is a zero of high order in an indeterminate geometric factor. Work in $\F_p[Z]/(Z^7)$, where all denominators of $b_i(Z)$ with $0\le i<p$ are units.
\begin{lemma}\label{det}
For $p\ge11$ and an indeterminate $Y$ put
\[
 \mathcal M_{d,j}(Y)=[Z^d]\sum_{i=0}^{p-1}Y^i b_i(Z)(Z+i)^j
 \qquad(0\le d,j\le6).
\]
Then
\[
 \det\mathcal M(Y)=(1-Y)^{7h}\qquad\text{in }\F_p[Y].
\]
\end{lemma}
\begin{proof}
For $i>h$ the numerator of $b_i$ contains $Z^7$ modulo $p$. The determinant therefore has degree at most $7h$ and takes value one at zero. Put $G(Z)=\prod_{j=1}^h(Z+j)^7$. The relation $h+1=1/2$ in $\F_p$ gives $G(Z)b_i(Z)=G(Z+i)$ by cancellation. Set $Y=1+U$ and multiply each column series by
\[
 G(Z)\sum_{\ell=0}^{p-1}\binom Z\ell U^\ell .
\]
In the basis $1,Z,\ldots,Z^6$ this is triangular with determinant $G(0)^7\ne0$. For $0\le\ell<p$ the coefficient of $U^\ell$ in column $j$ is the reduction modulo $Z^7$ of the polynomial
\[
 H_{\ell,j}(Z)=\sum_{i\in\F_p} G(Z+i)(Z+i)^j\binom{Z+i}{\ell}
\]
by Vandermonde convolution. This polynomial is invariant under translation by one before reduction. Hence it is a polynomial in $Z^p-Z$. Indeed the highest degree of a nonconstant invariant must be divisible by $p$ by inspecting its first difference. Subtract a multiple of the corresponding power of $Z^p-Z$ and descend in degree.

For a sum of translates of a monomial of degree $d$, terms of degree exceeding $d-(p-1)$ cancel because $\sum_{i\in\F_p} i^t=0$ for $0\le t<p-1$, with the constant monomial understood as one. Thus
\[
 \deg_Z H_{\ell,j}\le 7h+6+\ell-(p-1)=5h+6+\ell .
\]
For $\ell<h-3$ this is less than $3p$, and for $\ell<p$ it is less than $4p$ since $h\ge5$. As $Z^p-Z$ reduces to $-Z$ modulo $Z^7$, row three of the transformed matrix is divisible by $U^{h-3}$ and rows four through six by $U^p$. Thus the order of the determinant at one is at least $h-3+3p=7h$. The constant coefficient determines the sign.
\end{proof}

\subsection{The remainder space}
Write $\mathcal P=\Zp[x]_{\le6}$. For $f\in\R$ let $\nu(f)$ be the minimum valuation of its coefficients, with $\nu(0)=+\infty$. In this section $w$ is any $p$-adic unit whose residue is different from one.
\begin{lemma}\label{quot}
For $p\ge11$ there is a unique decomposition
\[
 f=C+\J_w Q,\qquad C\in\mathcal P,\quad Q\in\R
 \quad(f\in\R).
\]
The two projections do not decrease coefficient valuations. Write $\pi_w f=C$ and $M_w C=\pi_w\T_w C$. Then
\[
 \T_w\J_w Q=p^7\J_w\big(\Phi_w(x)Q(px)\big),\qquad
 \pi_w\T_w f=M_w\pi_w f.
\]
\end{lemma}
\begin{proof}
The leading term of $\J_w x^m$ is $(w-1)x^{m+7}$. Divide using this unit modulo each $p^d$. Uniqueness over $\mathbb Z/p^d$ follows by taking the highest nonzero term, so the decompositions are compatible and their limits are restricted. Linearity gives the valuation bound. The summand $t_k(w)\J_w Q(k)$ is the difference of successive values of $k^7 t_k(w)Q(k)$. Summing from $pk$ through $p(k+1)-1$ proves the displayed transfer identity at nonnegative integers and hence in $\R$. The projection identity follows.
\end{proof}

\begin{lemma}\label{inverse}
The matrix of $M_w$ in the monomial basis has the form
\[
 M_w=\operatorname{diag}(1,p,p^2,\ldots,p^6)N_w,\qquad
 N_w\in{\rm GL}_7(\Zp).
\]
For every $C\in\mathcal P$ and integer $s\ge0$,
\[
 \nu(\T_w^s C)=\nu(M_w^s C)
 =\min_{0\le a\le6}v_p((\T_w^s C)(a)).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{transfer} the image of each monomial has degree at most six modulo $p^7$. Thus the quotient in Lemma~\ref{quot} is a multiple of $p^7$. The coefficient of $x^d$ for $d\le6$ is divisible by $p^d$. Divide each such row by $p^d$ and reduce modulo $p$. Before multiplying by $\Phi_w$, the resulting matrix is $\mathcal M(\bar w)$ of Lemma~\ref{det} since the variable inside the sum is $px$. Multiplication by $\Phi_w$ acts by a lower triangular matrix with diagonal one, because $\Phi_w(0)=1$ and $[x^d]\Phi_w$ is divisible by $p^d$ in this range. The determinant of $N_w$ modulo $p$ is $(1-\bar w)^{7h}\ne0$.

The factorization gives $\nu(M_w C)\le \nu(C)+6$. Put $C_s=M_w^s C$ and decompose $\T_w^s C=C_s+\J_w Q_s$. Starting with $Q_0=0$, Lemma~\ref{quot} and the first paragraph of this proof give
\[
 \nu(Q_{s+1})\ge7+\min\{\nu(C_s),\nu(Q_s)\}\ge1+\nu(C_{s+1})
\]
by induction. Thus $\T_w^s C$ has the same valuation and the same leading reduction as $C_s$. A nonzero polynomial of degree at most six modulo $p$ cannot vanish at all seven arguments $0,\ldots,6$. This proves the last equality, also valid for the zero polynomial.
\end{proof}

\subsection{Proof of the equivalence}
The proof uses the full denominator. A fixed precision estimate could leave a small nonzero remainder.
\begin{proof}[Proof of Theorem~\ref{eq}]\phantomsection\label{peq}
For either weight $w=q,q^{-1}$, suppose $f=C+\J_w Q_0$ and put
\[
 X_f(m)=\sum_{j=0}^{m-1}t_j(w)f(j).
\]
If $v_p(X_f(m))\ge7W(m)$ for every $m\ge1$, the same bound holds for $X_C$ because $X_f(m)-X_C(m)=m^7t_m(w)Q_0(m)$. By block summation,
\[
 t_a(w)(\T_w^s C)(a)=X_C(p^s(a+1))-X_C(p^s a).
\]
Here $v_p(h_{pb})=v_p(h_b)$ by Lemma~\ref{transfer}, giving $W(p^s b)=s+W(b)$ for $b\ge1$. Both $W(a)$ for $a>0$ and $W(a+1)=v_p((2a+1)B_a)$ are at least $v_p(h_a)$. At $a=0$ the lower endpoint vanishes. Thus every value on the left after dividing by $t_a(w)$ has valuation at least $7s$. If $C\ne0$, Lemma~\ref{inverse} gives
\[
 7s\le\nu(M_w^s C)\le\nu(C)+6s
\]
for all $s$, a contradiction. Hence $C=0$.

Under \eqref{full} take $w=q$ and $f=A_0$, for which $X_f(m)=D_0(m)$. Under \eqref{half} take $w=q^{-1}$ and $f=\rho A_0$. By \eqref{esum},
$X_f(a+1)=-\chi E_0(2a+1)/8$, and the half denominator has valuation at least $7W(a+1)$. Both choices therefore give $A_0=\J Q_0$ for some $Q_0\in\R$, using the reflection of $\J$ in the second case. The condition on $w$ holds since $q-1=63$ and $p\ge11$.

For this $Q_0$, telescoping in both directions yields
\begin{align}
 D_0(m)&=m^7u_m Q_0(m),\nonumber\\
 E_0(2a+1)&=-8\chi(a+1/2)^7 v_a Q_0(-a-1/2).\label{ends}
\end{align}
The second identity follows by using Lemma~\ref{ref} and $q(a+1)^7v_{a+1}=(a+1/2)^7v_a$. In \eqref{full} set $m=p^s$, or in \eqref{half} set $2a+1=p^s$. The corresponding values $Q_0(p^s)$ or $Q_0(-p^s/2)$ are divisible by $p^{8+s}$. Continuity forces $Q_0(0)=0$.

Conversely, if \eqref{exact} holds, $A_0$ has degree at most seven modulo $p^8$ by Lemma~\ref{transfer}. Uniqueness in Lemma~\ref{quot} forces $Q_0$ to be constant modulo $p^8$, and $Q_0(0)=0$ makes $Q_0\in p^8 x\R$. Formula \eqref{ends} then gives both normalized laws. This proves Theorem~\ref{eq}.
\end{proof}

\subsection{A criterion for all seven valuation bounds}
We prove the equivalence for every integer $1\le r\le7$. Keeping the degree of the last transfer low will cover the prime eleven even though $t_6(w)$ is then a nonunit.

\begin{lemma}\label{growth}
Let $p\ge11$, let $w$ be as in Lemma~\ref{quot}, and take $f\in\R$. For $C=\pi_w f$ and $X_f(m)=\sum_{j<m}t_j(w)f(j)$ we have
\[
 \big(\forall s\ge0,\ \nu(M_w^s C)\ge rs\big)
 \ \Longleftrightarrow\
 \big(\forall m\ge1,\ v_p(X_f(m))\ge rW(m)\big)
 \qquad(1\le r\le7).
\]
\end{lemma}
\begin{proof}
The difference $X_f(m)-X_C(m)$ has valuation at least $7W(m)$ by the boundary computation above. It suffices to prove the result for $C$.

Suppose first that $v_p(X_C(m))\ge rW(m)$ for all $m$. We prove $\nu(\T_w^s C)\ge rs$ by induction. It holds at $s=0$. For the induction step let $g=p^{-r(s-1)}\T_w^{s-1}C$, an integral restricted series. Lemma~\ref{transfer} gives $\deg(\T_w g\bmod p^r)\le r-1$. For $0\le a<r$ evaluate
\[
 p^{r(s-1)}t_a(w)\T_w g(a)
   = X_C(p^s(a+1))-X_C(p^s a).
\]
After removing the first power of $p$ displayed on the left the right side has valuation at least $r+r v_p(h_a)$, since $W(a+1)$ and, when defined, $W(a)$ are at least $v_p(h_a)$. For $r\le6$ the values $h_a$ in use are units. For $r=7$ the extra term $7v_p(h_a)$ cancels the entire valuation of $t_a(w)$. In both cases $\T_w g(a)$ vanishes modulo $p^r$ at $r$ arguments with pairwise unit differences. Interpolation then gives $\T_w g\equiv0\bmod p^r$ coefficientwise. This proves the step and the forward matrix bound by projection.

Conversely, Lemma~\ref{inverse} gives $\nu(\T_w^s C)\ge rs$. We prove by strong induction on $m\ge1$, simultaneously for all $s\ge0$, that
\[
 v_p(X_C(p^s m))\ge rs+rW(m).
\]
A block from $p^s b$ through $p^s(b+1)-1$ has valuation at least $rs+7v_p(h_b)$. Write $m=pa+i$ with $0\le i<p$. For $i=0$ use induction at $(a,s+1)$ and $W(pa)=1+W(a)$. For $1\le i\le h$ start at $p^{s+1}a$ and add $i$ blocks. Here $W(m)=v_p(h_a)$, as each $h_{pa+j}$ for $0\le j\le h$ has valuation $v_p(h_a)$ by its adjacent factors. The starting sum is zero if $a=0$, covering $m=1$, and otherwise suffices by induction. For $i>h$ start at $p^{s+1}(a+1)$ and subtract the remaining blocks. Every $h_{pa+j}$ for $h<j<p$ has the extra factor $p(2a+1)$ up to units, hence valuation $1+W(a+1)=W(m)$. The starting sum again suffices by induction since $a+1<m$. This proves the estimate.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{integ}]\phantomsection\label{pinteg}
Reflection preserves $\mathcal P$ and its coefficient valuation since $\rho$ is an integral involution. By Lemma~\ref{ref}, $\rho M_q=\chi M_{q^{-1}}\rho$ on $\mathcal P$. Indeed $\rho$ maps the image of $\J_q$ onto the image of $\J_{q^{-1}}$, and the two transfers differ after reflection by a term in this latter image. In particular $\pi_{q^{-1}}\rho f=\rho\pi_q f$ for all $f\in\R$. Since $\rho P_0=-L_0/8$, the valuations of the two projected iterates agree. Lemma~\ref{growth} proves the equivalence at every $1\le r\le7$.

For $P_0$ of degree at most six either normalized dilation implies $\pi_q A_0=0$ by Theorem~\ref{eq}, or equivalently $M_q P_0=p^3P_0$. Reflection gives $M_{q^{-1}}L_0=\chi p^3 L_0$. Apply Lemma~\ref{growth} with $r=3$.
\end{proof}

The test in Lemma~\ref{growth} is finite over $\QQ$. For $C=0$ it holds automatically. Otherwise let $U=p^{-r}M_w$, and let $d\le7$ be the first index at which $U^d C$ lies in the span of its predecessors. If all iterates are integral, their $\Zp$-span is a free module of rank $d$, being a submodule of $\Zp^7$. It is stable under $U$, so its characteristic polynomial is integral. This polynomial is the monic relation of degree $d$ on $C$, by Cayley--Hamilton and independence of the first $d$ vectors. Conversely integrality of that relation and of these first $d$ vectors propagates to all iterates by substitution. Knowing the polynomial exactly is an essential part of this criterion.

\section{The central value and the next digit}

\subsection{A difference equation at the origin}
\begin{proof}[Proof of Theorem~\ref{centervalue}]\pt\label{pcenter}
First set $R(y)=y^2Q_1(0,y)$. Divide \eqref{res} by $x$ using Lemma~\ref{compat} before evaluating at $x=0$. There $U(0,z)=1$, $J_s(0,z)=z^4/(s+pz)^3$ and $A_-(0,z)=16z^4(z-1/2)^2$. Cancelling $16z^4$ gives the exact equation
\begin{equation}\label{rdif}
 R(z-1/2)-R(z+1/2)=
 \frac{p^6}{4}\sum_{s=1}^h\big((s+pz)^{-3}-(s-pz)^{-3}\big).
\end{equation}
In particular the whole slice $Q_1(0,y)$ is determined by this equation, since $R(0)=0$ and the nonnegative integers determine $R$.

We record a convergence fact for the finite averages used below. Let $a\in\Zp^\times$ and $b\ge1$ be integral. For $N=p^j$ or $2p^j$ the limit as $j\to\infty$ of
\[
 I_N(a,b)=\frac1N\sum_{i=0}^{N-1}(a+pi)^{-b}
\]
exists and is the same in the two cases. In fact the mean of $i^{\underline d}$ is $(N-1)^{\underline d}/(d+1)$ by finite differences. The mean of $i^d$ is thus a polynomial in $N$ of coefficient valuation at least $-\lfloor\log_p(d+1)\rfloor$. Expand $(a+pi)^{-b}$ in powers of $i$ with coefficient $\binom{-b}{d}p^d a^{-b-d}$. The resulting means converge uniformly since $d-\lfloor\log_p(d+1)\rfloor$ tends to infinity. They are integral, even uniformly in $b$, and evaluating at $N=0$ gives the limit.

Now take $N=p^j$ and $a_{s,i}=s+p(i+1/2)$. Sum \eqref{rdif} at $z=i+1/2$, replacing $i$ by $N-1-i$ in the negative shifts. Since $R(0)=0$,
\[
 Q_1(0,N)=\frac{p^6}{4N^2}
 \sum_{s=1}^h\sum_{i=0}^{N-1}
 \big((a_{s,i}-pN)^{-3}-a_{s,i}^{-3}\big).
\]
The linear term of the difference is $3pN a_{s,i}^{-4}$. Each term of order $l\ge2$ after summation and division by $N^2$ has valuation at least $l+(l-1)j$, by the integrality of the means. Thus
\begin{equation}\label{centermean}
 Q_1(0,0)=\frac{3p^7}{4}\lim_{j\to\infty}
 \frac1N\sum_{s=1}^h\sum_{i=0}^{N-1}a_{s,i}^{-4}.
\end{equation}
Replacing $s$ by $-s$ gives the same limit, by reversal of $i$ followed by expansion in $pN$ with the same bound on the means.

For an integer $M$ divisible by $p$ set $W_M=M^{-1}\sum_{1\le j<M,\ p\nmid j}j^{-4}$. The limits of $W_{pN}$ and $W_{2pN}$ exist and coincide by splitting into residue classes and using $I_N$ and $I_{2N}$. On adjoining the negative $s$ in \eqref{centermean}, the integers $2a_{s,i}$ run once over the odd positive integers below $2pN$ coprime to $p$. Hence the doubled mean tends to the limit of
\[
 16p(2 W_{2pN}-2^{-4} W_{pN}).
\]
The factor $2^{-4}$ removes the even indices. Multiply by $3p^{7-\ep}/8$ to obtain \eqref{ave}. The first limit there is continuity of $Z_p$ at zero.

\subsection*{Precision of the finite means}
Put $P'=p^r$ and $W_{P'}^{(b)}=(P')^{-1}\sum_{1\le j<P',\ p\nmid j}j^{-b}$. The preceding residue-class argument shows
\[
 pW_{P'}^{(b)}\in\Zp,\qquad
 pW_{P'}^{(b)}\equiv\sum_{s=1}^{p-1}s^{-b}\pmod p ,
\]
because each positive degree $d$ in the expansion of $I_{p^{r-1}}$ has valuation at least $d-\lfloor\log_p(d+1)\rfloor\ge1$. Write $W_\infty$ for the last limit in \eqref{ave}. Expand over classes $j+P'i$ modulo $P'$ and take the limit of the means of $i^l$, denoted by $\mu_l$. As already proved, $\mu_l$ is the value at zero of the polynomial mean. The formulas for sums of the first three powers give $\mu_1=-1/2$, $\mu_2=1/6$, $\mu_3=0$. Thus
\[
 W_\infty-W_{P'}^{(4)}
 =2P'W_{P'}^{(5)}+\tfrac53(P')^2W_{P'}^{(6)}
   +O(p^{3r-1}).
\]
Here and below $O(p^v)$ means an element of $p^v\Zp$. For $l\ge4$ the valuation is at least $lr-1-\lfloor\log_p(l+1)\rfloor\ge3r-1$, since $\lfloor\log_3(l+1)\rfloor\le l-3$. Pairing $j$ with $P'-j$ gives
\[
 2W_{P'}^{(5)}=-5P'W_{P'}^{(6)}+O(p^{2r-1}).
\]
Indeed the term of index $l\ge2$ in the binomial expansion of $(1-P'/j)^{-5}$ is an integer times $(P')^lW_{P'}^{(5+l)}$. Combining the expressions leaves
\[
 W_\infty-W_{P'}^{(4)}=-\tfrac{10}3(P')^2 W_{P'}^{(6)}+O(p^{3r-1}).
\]
The sum of the inverse sixth powers is $-1$ modulo $p$ for $p=3,7$ and zero at every other odd prime. Therefore $W_{P'}^{(6)}$ has valuation exactly $-1$ at $3,7$ and is integral otherwise. Multiplying by $93p^{8-\ep}/8$ proves the claimed precision and exactness. At five one gains a digit from $p^{8-\ep}$, and at thirty-one one gains a digit from $93$.
\subsection*{Keeping the degree under control}
For $p\ge11$ write $\Phi=\exp L^*$ as in Lemma~\ref{scale}, and truncate each $F$ in $L^*$ to the summands $t<h$ of \eqref{log}, obtaining $L_0^*$. For $t<h$, the coefficient valuations of each summand are at least $2t+1$ and its degree is at most $2t+1$. The linear term $4xl$ has valuation at least one. The discarded summand with $t=h$ has valuation at least $p-2$ by \eqref{log} and the denominator bound on $S_t^*$. For $t\ge h+1$, the lower bound $2t-2\lfloor\log_p(2t+1)\rfloor$ starts at $p-1$ and never decreases. Thus
\[
 \Phi\equiv \sum_{j=0}^{p-1}\frac{(L_0^*)^j}{j!}\pmod {p^{p-2}}.
\]
Indeed $j-v_p(j!)\ge p-1$ for $j\ge p$, and exponentiating the discarded terms preserves their valuation bound. The polynomial on the right has coefficients of valuation at least their total degree.

Write $D_*+p^3P(x,k)=\Phi B$ in \eqref{dstar}. Every coefficient of $B$ has valuation at least its degree, by expansion of the scaled linear factors. Also $B\in p^3\Zp\langle x,k\rangle$, because \eqref{hc} and Lemma~\ref{digit} give $D_*\in p^8\Zp\langle x,k\rangle$ and $\Phi$ is invertible. This last factor $p^3$ allows the displayed approximation of $\Phi$ to be used modulo $p^{p+1}$ in $\Phi B$. Thus $D_*$ has degree at most $l-1$ modulo $p^l$ for every $1\le l\le p+1$.

Substitute $Q=p^8 x\mathcal Z_p$ in \eqref{hc}. Modulo $p^d$, any nonzero leading homogeneous part of $\mathcal Z_p$ contributes to $p^{-8}D_*$ in degree eight higher by multiplication by
\[
 x^4\big(64(x^2-k^2)^2-(x^2-4k^2)^2\big).
\]
This multiplication is injective over $\mathbb Z/p^d$ because its leading coefficient in $x$ is the unit $63$. Translation of $x$ by one preserves highest homogeneous parts. The bound at $l=8+d$ now gives $\deg(\mathcal Z_p\bmod p^d)\le d-1$. The interpolation assertion follows since the differences among $1,\ldots,d$ are units.
\end{proof}

\subsection{The coefficient of the linear term}
\begin{proof}[Proof of Theorem~\ref{derivative}]\pt\label{pderivative}
For $p\ge11$ the fourth and sixth inverse powers sum to zero modulo $p$ on $1,\ldots,h$ by pairing and cyclicity. Expand the mean in \eqref{centermean} in powers of $p(i+1/2)/s$. The linear term has mean tending to zero since the mean of $i+1/2$ is $N/2$. The quadratic term is a multiple of $p^2 H_h^{(6)}$ times an integral mean. For degree $d\ge3$, $d-\lfloor\log_p(d+1)\rfloor\ge3$. We conclude that $Z_p(0)\equiv 3H_h^{(4)}/(4p)\bmod p^2$.

Theorem~\ref{centervalue} and evenness in $k$ give $Q_1(x,k)\equiv p^8(c_p+b x)\bmod p^{10}$ for some $b\in p\Zp$. Since $\mathcal V(1)$ has fifth coefficient $-32$, equation \eqref{res} with zero remainder gives
\[
 -32p^8 b\equiv [xz^5](V_*/x)\pmod {p^{10}} .
\]
For the central contribution let $F_5=[y^5]F(y)$. The derivative of $U$ in $x$ at zero equals $4(F'(z)-F'(2z))$ by oddness of $F$. It has no constant term and its coefficient at $z^4$ equals $-300F_5$. Thus the central contribution is $-1200p^3F_5$. From \eqref{first} and \eqref{log},
\[
 F_5\equiv-\frac{p^4}{10}\sum_{s=1}^h\frac1{s^2(p-s)^2}\pmod {p^7},
\]
since $t=1$ has degree three and the summands with $t\ge3$ have valuation at least seven, by the preceding proof.

To compute the other contribution, put $J_s(x,z)=(x+z)^2(x-2z)^2R_s(px,pz)$ and $H_j(v)=\sum_{i=1}^j(i+v)^{-1}$. Cancellation at $x=0$ and logarithmic differentiation of the factors in \eqref{js} give
\begin{align*}
 R_s(0,v)&=\frac1{4(s+v)^3},\\
 \frac{\partial_1R_s(0,v)}{R_s(0,v)}
 &=2\big(H_{s-1}(v)+H_s(v)-H_{2s-1}(2v)-H_{2s}(2v)\big)\\
 &=4\big(H_s(v)-H_{2s}(2v)\big)-(s+v)^{-1}.
\end{align*}
The quartic and its $x$-derivative at zero are $4z^4$ and $4z^3$. Hence
\[
 [xz^5]J_s=4p^2\big([v^2]R_s(0,v)+[v]\partial_1R_s(0,v)\big)=p^2 C_s .
\]
In the last equality the coefficient of $s^{-5}$ is $6+3+1=10$, and the derivatives of the two harmonic sums produce $-H_s^{(2)}+2H_{2s}^{(2)}$. The derivative of $U$ contributes nothing here because it starts in degree two and $J_s(0,z)$ in degree four. The odd difference doubles the coefficient. Thus
\[
 -32p^8 b\equiv-1200p^3F_5+8p^8\sum_{s=1}^h C_s\pmod {p^{10}} .
\]
Substitution gives $b\equiv b_p\bmod p^2$, proving also $b_p\in p\Zp$.

When $s_p=b_p/p$ is a unit, write
\[
 (\mathcal Z_p(x,k)-c_p)/p=s_p x+pG(x,k)
\]
with $G$ integral restricted. Its difference at $x,y$ is divisible by $x-y$ by factoring the difference of each monomial and taking limits. The valuation assertion follows. For target $c_p+pT$, iterate $x\mapsto s_p^{-1}(T-pG(x,k))$ starting at zero. Each step gains one digit in the difference, also in coefficient norm over $\Zp\langle k,T\rangle$. Completeness gives the inverse as a restricted series. Substituting $T=-c_p/p$ when integral gives the unique root. The two relevant reductions are
\[
\begin{array}{c|rrr}
 p& c_p/p\bmod p&s_p\bmod p&\xi_p(k)\bmod p\\\hline
 31&21&19&25\\
 37&5&24&26
\end{array}
\]
obtained by the displayed finite sums using inverses modulo $p^3$ before either division by $p$. The third column of values equals the negative ratio of the first two. Theorem~\ref{main} and the difference formula give the asserted orders, with infinite valuation allowed for zero.
\end{proof}

\section{Critical points and exceptional primes}
\begin{proof}[Proof of Theorem~\ref{critical}]\pt\label{pcritical}
For small primes we need a coefficientwise calculation, since a polynomial which is zero at every residue need not have zero coefficients. The following table lists all surviving terms in $\mathcal Z_p$ modulo $p^{11-\ep}$, in the indicated order.
\begin{equation}\label{smalltable}
\begin{array}{r|r|rrrr}
 p&p^{11-\ep}&1&x&x^2&k^2\\\hline
 3&27&22&3&9&24\\
 5&625&284&350&125&0\\
 7&343&46&280&21&308\\
 11&1331&1229&968&363&605
\end{array}
\end{equation}
Here are explicit instructions and bounds for deriving the table. They use the same polynomials as the infinite proof, now with rational coefficients. The program \texttt{small.py} implements these operations exactly.

\begin{enumerate}
\item Replace $F$ by $\sum_{t=1}^5\gamma_t S_t^*$. To compute $S_t^*$ start with $R(x)=(x^2+x)^t$. For $j=2t,\ldots,0$ add $c x^{j+1}$ to the answer and subtract $c((x+1)^{j+1}-x^{j+1})$ from $R$, where $c=[x^j]R/(j+1)$. The discarded terms of $F$ belong to $p^9\R$. At $t=6$ use $12-v_p(6)-\lfloor\log_p13\rfloor\ge9$. For $t\ge7$ the bound $2t-2\lfloor\log_3(2t+1)\rfloor$ starts at ten and is nondecreasing.
\item Form the polynomial $L$ for $\log U$ from this replacement. Use $1+L+L^2/2+L^3/6$ for $U$ modulo $p^9$. Indeed $L$ has valuation at least three by Lemma~\ref{slope} and its proof, and $3j-v_p(j!)\ge9$ for $j\ge4$.
\item For each $J_s$, keep the quartic intact and expand the remaining factor through total degree five in $px,pz$, by the finite geometric sum at each unit denominator. The omitted terms have valuation at least six. Inserting these data in \eqref{vstar} gives $V_*/x$ modulo $p^{12}$.
\item Start with this polynomial as residual $R$. For $m=4,3,2,1,0$ in that order set
\[
 b_m=-\frac{[z^{2m+5}]R}{32(m+1)},\qquad
 R\longleftarrow R-b_m\mathcal V(k^{2m}).
\]
The output for the table is $p^{-\ep}\sum_{m=0}^4 b_m k^{2m}$. The division loses at most $v_p(5!)\le1$ digit. Earlier terms of the infinite descent with $m\ge5$ affect the unscaled quotient only at valuation at least $m+8-\lfloor m/2\rfloor\ge11$ by Lemma~\ref{division}. Thus reducing after division is valid to the displayed precisions.
\end{enumerate}

At $337$ only the univariate result is needed. By Theorem~\ref{centervalue} it is quadratic or lower modulo $p^3$. At $1,2,3$ the values of $Z_p$ modulo $p^3$ are $13436492,27519048,6508783$. To obtain them, start with $B_0=1$, use $B_{j+1}=(4j+2)B_j/(j+1)$ in integers, and sum $P(j) B_j^7 256^{-j}$ up to each endpoint modulo $p^{11}$. Subtract $p^3 S_m$ from $S_{pm}$ for $m=1,2,3$, then divide by $p^8$ and the unit $m^8u_m$. The second difference divided by two is the quadratic coefficient, giving
\[
 Z_{337}(x)\equiv 2533868+337^2(82x+14x^2)\pmod{337^3}.
\]
The three original sums and the interpolation can also be checked with \texttt{lift.py}.

At three and five the series $(Z_p(x)-Z_p(0))/p^r$ with $r=1,2$ reduces to $x$ and $4x$ respectively. The contraction argument of Theorem~\ref{derivative} gives both assertions. At the remaining three primes the same scaled series reduces to $a x^2+b x$, with
\[
 (p,r,a,b)=(7,1,3,5),\quad(11,2,3,8),\quad(337,2,14,82).
\]
Its derivative reduces to $2ax+b$. Since $2a$ is a unit, the same contraction gives a unique zero $\tau$ reducing to $-b/(2a)$. Translate by $\tau$ and use the zero derivative to write, with $y=x-\tau$,
\[
 Z_p(\tau+y)-Z_p(\tau)=p^r a y^2(1+pJ(y)),\qquad J\in\R.
\]
To obtain the square root of $1+pJ$ start with $t=0$ and iterate $t\mapsto (J-pt^2)/2$ in the coefficient norm. The map gains a digit, so the limit satisfies $(1+pt)^2=1+pJ$. Now $u(x)=y(1+pt(y))$ is bijective and preserves distances by the same contraction for its inverse. This proves the asserted form. In particular a target other than $Z_p(\tau)$ has two inverse images exactly when its difference from $Z_p(\tau)$ divided by $p^r a$ is a nonzero square in $\Zp$, and none otherwise.
\end{proof}

\subsection*{A full reciprocal block}
The additional prime-length congruence mentioned in \cite[Remark~32]{sun} follows at once, and one can keep the factors of the multiplier. Indeed for every odd prime and $m\ge1$,
\begin{equation}\label{remark32}
 V_{pm}-\chi p^3 V_m\in p^7 m^7v_m\Zp .
\end{equation}
To see this, start with $E(2m-1)$ and add the tail from $p(m-1)+h+1$ to $pm-1$. By Theorem~\ref{main} and $v_{m-1}(m-1/2)^7=q m^7 v_m$ the first term equals
\[
 8\chi p^{\ep}q (m-1/2)m^7v_m Z_p(1/2-m).
\]
Each tail term has the required valuation by the factor $p^7(m-1/2)^7$ in $b_i(p(m-1))$ for $i>h$ and the unit value of $\Phi_{q^{-1}}(m-1)$. In particular $V_p\equiv\chi p^3\bmod p^7$. This computation applies independently of the status of the infinite series in that remark.

\section{Consequences and limits}
Theorem~\ref{main} supplies the two unnormalized congruences for every prime $p\ge7$,
\begin{align*}
 D(m)&\equiv p^8 \frac{93}{10}\B_{p-5}\,m^8 u_m\pmod {p^9},\\
 E(2a+1)&\equiv \frac{\chi p^8}{32}\frac{93}{10}\B_{p-5}
                    (2a+1)^8v_a\pmod {p^9}.
\end{align*}
For instance at $p=11$ the common normalized digit is $8$, so $D(1)$ has valuation eight. At $p=31$ the numerator $93$ makes the digit vanish. At $p=5$ the valuation of $D(1)$ is exactly seven, as one also sees from
\[
 \frac{2(S_5-5^3)}{5^7}=\frac{1450251319}{16777216}.
\]
For $m=p^s$ the full denominator in the question has valuation $8(s+1)$. Thus the information in Theorem~\ref{main} goes beyond the unnormalized congruences even at a fixed prime.

One can also compare the two normalized sequences across truncations. For $m\equiv-a-1/2\pmod {p^j}$ the displayed quotients below agree:
\[
 \frac{D(m)}{p^{\ep}m^8 u_m}\equiv
 \frac{32 E(2a+1)}{\chi p^{\ep}(2a+1)^8v_a}\pmod {p^j}
 \qquad(j\ge1).
\]
Indeed integral polynomials preserve congruences, and $Z_p$ is a uniform limit of such polynomials. In fact Theorem~\ref{main} gives a further digit in the last comparison, since every positive-degree coefficient of $Z_p$ lies in $p\Zp$. Theorem~\ref{derivative} makes the valuation exact when $b_p/p$ is a unit and the two arguments have known distance. At $p=31,37$ the growth of each individual normalized quotient is controlled by its distance to the root. At $p=7,11,337$ the critical-point description is quadratic. We give no classification of the primes where the slope vanishes. The general-weight criterion does not classify all admissible polynomial weights and its division by $q-1$ does not apply at three or seven. The direct argument for the specific pair avoids that restriction. No claim of absolute priority is made.

\section{Code and reproducibility}
The computational supplement \cite{softwareSeries} contains the code and reference outputs for this paper in directory \texttt{C32}. From the archive root run \texttt{python3 replay.py --paper 32} with assertions enabled. The full archive, including the instructions for independent checks, is available at \href{https://doi.org/10.5281/zenodo.25704917}{doi:10.5281/zenodo.25704917}.

The supplementary program \texttt{verify.py} checks the cleared polynomial identity, the compatibility matrix and the two leading multipliers, and tests the finite boundaries and normalized quotients by independent rational summation. Its cases include both small primes and multipliers with carries. The additional check \texttt{vertical.py} divides $V_*/x$ through degree $25$ in $z$ for nonnegative integral $x$, using
\[
 F(x+z)+F(x-z)=\sum_{i=0}^{x-1}\log\big(g(i+z)g(i-z)\big)
\]
by oddness and the difference of $F$. For $m\ge11$ the discarded degrees $2m+5$ contribute with valuation at least $m+8-\lfloor m/2\rfloor\ge14$ after division by the estimates of Lemma~\ref{division}. The values of $Q_1(x,k)$ for $x>2k$ are compared with $\D_x(k)/(xN(x,k))$ modulo $p^{12}$.

The separate program \texttt{digits.py} tests a consequence modulo $p^9$ at the $665$ primes from eleven through $5000$. It records the constant $d_p$ and the nine residues $A_0(j)/p^8$ modulo $p$ at $j=0,\ldots,8$ for $P_0=P$. By Theorem~\ref{main} these should equal
\[
 d_p\big((2j+1)^7(j+1)/2-j^8\big)\pmod p
\]
because $A_0=\J(p^8xZ_p(x))$. At $11,13,17$ the code uses exact rational arithmetic before reduction. For larger primes it removes powers of $p$ in the ratio $u_j/u_{j-1}=(2j-1)^7/(2j^7)$ and restores $p^7$ only on the upper half of each block. There are no higher factors up to index $9p-1$ since $18p<p^2$. The original terms $u_0,\ldots,u_8$ are units there. The program \texttt{check.py} independently recomputes a subset of the original sums, verifies the residue relations throughout the table and tests the determinant. The README specifies the ranges, versions and commands. All checks in this supplement use deterministic CPU arithmetic. The finite calculations for Theorem~\ref{critical} and the examples in Theorem~\ref{derivative} are specified explicitly in their proofs. The larger tests below are supplementary.

Run \texttt{python3 small.py} with SymPy for the polynomial reduction \eqref{smalltable} and an additional check at $13$. Run \texttt{python3 lift.py} for the harmonic reduction and the independent original sums. It compares both arguments $1,-1/2$ modulo $p^2$ for the $665$ primes from $11$ through $5000$. Among these, the central digit vanishes at $31,37$, and the slope digit $b_p/p$ vanishes at $11,337$. For each prime in $3,5,7,11,13,31,37$ it tests the mean estimate directly for all positive $r$ with $p^r<150000$, also checking sharpness at three and seven. The program compares the small polynomials at $506$ arguments, and at $31,37$ interpolates from twelve original sums modulo $p^{12}$. It checks other full and half values, the central mean and lifting of the zero through eleven digits. For the mean it uses $\lim_{N\to0}N^{-1}\sum_{i<N}(i+1/2)^r=\B_r(1/2)$ along $N=p^j$ from the Bernoulli polynomial difference formula. Indeed the average is the quotient $(\B_{r+1}(N+1/2)-\B_{r+1}(1/2))/((r+1)N)$ and the derivative follows from the generating function. For precision $p^t$ it discards terms with $r\ge2(t+3)$, whose valuations after division by $p$ are at least $r-\lfloor\log_p(r+1)\rfloor-1\ge t$.

\section*{Provenance statement}
ChatGPT and OpenAI Codex assisted with mathematical exploration, development of the arguments, drafting and computational checks. The calculations are exact finite checks of the identities specified above. The text combines human writing and AI-generated material. Some parts of this contribution have been checked and understood by a human. No formal verification of the general arguments or independent peer review is claimed.

\end{document}